\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{graphicx,lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,microtype}
\usepackage[margin=1.01in]{geometry}
\usepackage[hidelinks]{hyperref}
\pdfinfoomitdate=1 \pdftrailerid{} \pdfsuppressptexinfo=15
\hypersetup{pdftitle={Optimal finite Gaussian catalysts for borrowing Bell pairs},pdfauthor={Mark Gladden - Astra 6.2}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\sort}{sort}
\newcommand{\BG}{B_{\rm G}}

\newcommand{\eps}{\varepsilon}
\newcommand{\one}{\mathbf1}
\newcommand{\ket}[1]{\lvert #1\rangle}

\newcommand{\ee}{\mathrm e}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\title{Optimal finite Gaussian catalysts for borrowing Bell pairs}
\author{Mark Gladden - Astra 6.2\\[-1pt]\small EQP.ai research laboratory}
\date{}
\begin{document}
\maketitle
\begin{abstract}
How many fermionic modes does a pure Gaussian catalyst need to lend Bell pairs while remaining close to its initial state? For every finite pure catalyst and every number of canonical Bell pairs, we determine the optimal joint root fidelity under local Gaussian unitaries. A Grassmannian triangle inequality bounds the fidelity by a sorted matching of entanglement angles, and a pair permutation attains the bound. At fixed trace error the least number of catalyst modes per party grows quadratically in the number of borrowed pairs, with a sharp leading coefficient. We also refine a covariance-density bound for passive mixed states and derive a Gaussian yield law for regular entanglement-energy ladders under explicit tail hypotheses. Under a logarithmic Schmidt-rank central limit, the known fidelity limit for local operations with classical communication bounds unrestricted local unitaries from above. A binary example shows that these unitaries need not attain it. Finally, we evaluate finite supported circuits in the half-filled XX vacuum with its exterior reference intact. Under an interval mutual-information assumption the number of pairs obtainable in bounded-strength local evolution grows at most logarithmically with elapsed time. A square-root logarithmic yield law with global vacuum return remains open.
\end{abstract}

\section{One Bell pair and two endpoints}
Take a pair in the state
\[
   v(t)=\cos(t)\ket{00}+\sin(t)\ket{11},\qquad 0\leq t\leq a=\pi/4 .
\]
To lend a Bell pair, a catalyst must approximate the transformation from $v(0)$ to $v(a)$ while returning every catalyst mode. A ladder of intermediate pairs can share the angle change. Cleve's explicit qubit construction \cite[\S12.3.1, Eqs.~(234)--(239)]{Cleve} shifts $n$ uniformly spaced pairs, the largest of which is already a Bell pair. The output is an exact Bell pair, and the return overlap is $\cos(a/n)^n$. Pair shifts, in particular this one-pair mechanism, are not new. Cleve's definition, like ours, compares the \emph{joint} return and output. His construction makes the output exact; optimizing joint fidelity need not do so. Even with a single catalyst pair, two overlaps matter:
\[
   \langle v(t),v(0)\rangle\,\langle v(a),v(t)\rangle
      =\cos(t)\cos(a-t).
\]
The best choice is $t=a/2$. It does not extract a perfect Bell pair, but its joint root fidelity is $\cos(a/2)^2$, larger than $\cos a$. With $n$ free pairs the joint optimum uses $n+1$ equally spaced increments, not $n$. Why should an arbitrary local Gaussian transformation, able to mix particles and holes across all modes on each side, do no better than a shift?

The answer is a comparison of principal angles. Each Gaussian state's annihilator space makes a list of angles with Alice's one-particle and hole space. Local Gaussian transformations preserve that list. The triangle theorem for subspaces bounds the overlap of two states by sorted angle matching, and the bound is attained for the catalytic task. For $m$ borrowed pairs the optimal arrangement splits into $m$ chains. Their lengths differ by at most one, even when $m$ does not divide $n$. At trace error $\eps\in(0,1)$, the number of catalyst modes required on each side is
\begin{equation}\label{eq:cost}
 n_{\min}(m,\eps)\sim\frac{\pi^2m^2}{16[-\log(1-\eps^2)]}\qquad(m\longrightarrow\infty).
\end{equation}
Independent copies of Cleve's ladder already attain the leading coefficient in \eqref{eq:cost}. The finite optimum and its converse concern all even local Gaussian controls; the mode count is not a lower bound on elapsed time.

Embezzlement with unrestricted entanglement catalysts goes back to van Dam and Hayden \cite{vdh}. Critical free fermions provide qualitative universal embezzlers \cite{critical}. Kera, van Luijk, Stottmeister and Wilming \cite{Kera} proved Gaussian embezzlement criteria and a finite passive-marginal bound using covariance alignment. We use their marginal task (Eq.~(5) and Theorem~1, Eq.~(6)) for the quantitative refinement in Section~\ref{sec:density}. A different Gaussian occurs in the work of Zhang, Liu and Chen \cite{zhang}: the word describes a probability limit in logarithmic Schmidt rank, and the controls allow general local operations and classical communication (LOCC). Neither that curve nor a pair permutation alone identifies the Gaussian local-unitary optimum. Sections~\ref{sec:ladder} and \ref{sec:rank} keep these meanings separate.

The spatial comparison in Sections~\ref{sec:time} and \ref{sec:xx} concerns another operational distinction. The two parties may act in parallel arbitrarily far from their output. Output locality remains useful, but does not turn the vacuum inside a causal cone into a pure catalyst. We give an explicit obstruction to that inference, a weaker time bound, and finite circuit values that retain the actual exterior.

\section{Angle matching on Gaussian local orbits}\label{sec:orbit}
We use natural logarithms, root fidelity $B(\rho,\sigma)=\|\sqrt\rho\sqrt\sigma\|_1$, and trace distance $D(\rho,\sigma)=\tfrac12\|\rho-\sigma\|_1$. For pure states $B=|\langle\psi,\phi\rangle|$ and $D^2=1-B^2$. Each party has $n$ fermionic modes. A Gaussian unitary is generated by an even quadratic Hamiltonian, represented by a special orthogonal transformation of the Majorana operators. A passive transformation conserves particle number. The pure states have definite parity, all output encodings have compatible total parity, and clean local workspace must return to its original product state in the comparison. The canonical Bell target is the even pair $v(a)$; a passive one-particle encoding is specified separately below. Equality claims do not equate arbitrary orientations or encodings.

Let $Q_P$ be an orthonormal frame for a $p$-plane $P$. The principal angles between $P,Q$ are the increasing list $\gamma$ with $\cos\gamma_j$ the decreasing singular values of $Q_P^*Q_Q$. The next lemma is a direct consequence of the symmetric-gauge angle inequality of Qiu, Zhang and Li \cite[Theorem~2]{QZL}; we give the proof via Neretin below.
\begin{lemma}[Three subspaces]\label{lem:angles}
For three $p$-planes $E,P,Q$ write $\alpha,\beta,\gamma$ for the ordered angle lists of $(E,P),(E,Q),(P,Q)$, respectively. Then
\begin{equation}\label{eq:angle}
       \prod_j\cos\gamma_j\ \leq\ \prod_j\cos(\alpha_j-\beta_j).
\end{equation}
\end{lemma}
\begin{proof}
If a $\gamma_j$ equals $\pi/2$, there is nothing to prove. Put $f(t)=-\log\cos t$ on $(-\pi/2,\pi/2)$ and set it equal to $+\infty$ outside that interval. The function is even and convex. Neretin's Theorem B \cite{Neretin} supplies a lift $\widetilde\beta$ whose cosines coincide up to permutation with those of $\beta$ and such that $\widetilde\beta-\alpha$ belongs to the convex hull of the signed permutations of $\gamma$. The theorem applies to complex subspaces by realification: every angle is then repeated twice, and the argument below yields the square of~\eqref{eq:angle}. If needed, enlarge the ambient space by zero coordinates. Jensen's inequality for $\sum f$ implies $\sum f(\widetilde\beta_j-\alpha_j)\leq\sum f(\gamma_j)$. For $\alpha_j,b\in[0,\pi/2]$ the closest representative of $\{\pm b+2k\pi\}$ to $\alpha_j$ is $b$. Replacing lifted angles by the original angles cannot increase the cost. Sorted matching minimizes that cost: for $u\le v$, $b\le d$, convexity gives $f(u-b)+f(v-d)\le f(u-d)+f(v-b)$ by monotonicity of the increments of $f$. Uncross and exponentiate.
\end{proof}

In the complex Nambu space, spanned by the annihilation and creation labels, a pure Gaussian vector is specified up to phase by the half-dimensional space $P$ of operators that annihilate it. For two pure Gaussian vectors on $2n$ total modes the transition determinant is
\begin{equation}\label{eq:transition}
    B^2=|\det(Q_P^*Q_Q)|=\prod_{k=1}^{2n}\cos\gamma_k .
\end{equation}
To see this, use the same change of quasiparticle coordinates for both vectors, taking the source to the vacuum. In the relative Bogoliubov pair normal form the target is a product of blocks $u+v c_i^\dagger c_j^\dagger$ on that vacuum with $|u|^2+|v|^2=1$. Each block contributes $|u|$ to the physical overlap and two singular values $|u|$ to the frame overlap. Filled unpaired modes give a zero on both sides. This proves~\eqref{eq:transition}, including orthogonal states by continuity or the filled-mode observation. The square root of the determinant is indispensable. Equation~\eqref{eq:transition} is also the pure-state specialization of Araki's transition determinant in Kera et al.\ \cite[Eq.~(A.44)]{Kera}, for canonical purifications. Their marginal-to-joint estimate \cite[Eq.~(A.64)]{Kera} has square-root slack and is not the fixed-catalyst equality in Theorem~\ref{thm:fixed}.

The bipartite modewise normal form \cite{Botero,Spee} gives a product of pairs $v(\theta_j)$ up to local orthogonal coordinate changes. Fold each angle into $[0,a]$ by placing the smaller occupation $\min(\nu_j,1-\nu_j)=\sin^2\theta_j$ second. Orientation-changing coordinates are legitimate for describing a vector, not necessarily for physically transforming it by even unitaries. Take $E_A$ to be Alice's $2n$-dimensional Nambu subspace. On a canonical pair two orthonormal annihilators have Alice projection lengths $\cos\theta_j,\sin\theta_j$ (they are linear combinations of $c_A,c_B^\dagger$ and $c_B,c_A^\dagger$, respectively). Their Alice projections are orthogonal. Therefore the angles with $E_A$ are the sorted concatenation of $\theta$ and $\pi/2-\theta$.

\begin{theorem}[Local-orbit upper bound]\label{thm:orbit}
For bipartite pure Gaussian states with ordered folded angle lists $\theta,\phi$ of length $n$, the root fidelity after any product of even local Gaussian unitaries is at most
\[
                         \prod_{j=1}^n\cos(\theta_j-\phi_j).
\]
Aligned canonical pairs attain the bound.
\end{theorem}
\begin{proof}
Local transformations preserve $E_A$ and both angle lists with it. Apply Lemma~\ref{lem:angles} with the transformed source and target annihilators. The products over the two halves of the doubled list agree. Taking the square root in~\eqref{eq:transition} proves the bound. Aligned pairs give the claimed product by direct inner multiplication.
\end{proof}
Folded data alone do not classify every connected local orbit. For one mode per party, the local even groups only change phases and cannot exchange unequal Schmidt weights. We next use a common frame in which the required alignment really is available.

\section{The finite-mode optimum}\label{sec:finite}
\begin{theorem}[Fixed catalyst]\label{thm:fixed}
Append $m$ empty output pairs to a pure Gaussian catalyst with $n$ folded angles $\theta$. Let $s=\sort(\theta\cup 0^m)$ and $t=\sort(\theta\cup a^m)$, where superscripts indicate multiplicity. The exact maximum joint root fidelity with the original catalyst and $m$ canonical Bell pairs is
\begin{equation}\label{eq:fixed}
                \BG(\theta,m)=\prod_{j=1}^{n+m}\cos(s_j-t_j).
\end{equation}
Extra clean Gaussian product workspace cannot increase it.
\end{theorem}
\begin{proof}
The upper bound is Theorem~\ref{thm:orbit}. In a canonical basis a common pair permutation on Alice and Bob realizes exactly the sorted matching. The pairs have even degree, so permuting whole pairs introduces no interpair sign. A mode permutation on either side is a passive unitary, hence has real Majorana determinant $+1$. Use the same local catalyst frame $W$ in source and target, extending it by the identity on outputs. Conjugation of either implementing permutation by $W$ has positive real determinant even if $W$ itself reverses orientation. It is therefore implementable by an even quadratic unitary. Additional empty modes introduce identical leading zeros in the sorted lists, which pair off at unit overlap. A fixed local pure Gaussian workspace can be put in this frame on both sides of the comparison. Unbalanced numbers of local spectators may be padded by clean modes on the shorter side for the upper bound.
\end{proof}

Among compatible canonical $m$-pair targets with the same product input, the Bell insertion is the hardest: each ordered target angle lies between the corresponding entries for all-zero and all-$a$ insertion, so every cosine loss is largest for the latter. This statement does not cover incompatible parity sectors.

\begin{theorem}[Best finite catalyst]\label{thm:best}
For $m\ge1$, write $n=qm+s$, $0\le s<m$. Among all pure Gaussian catalysts with $n$ modes per side,
\begin{align}
 \max_\theta\BG(\theta,m)
 &= \left[\cos\frac{a}{q+2}\right]^{s(q+2)}
    \left[\cos\frac{a}{q+1}\right]^{(m-s)(q+1)} .\label{eq:best}
\end{align}
If $n\to\infty$ and $m/\sqrt n\to x<\infty$, the root fidelity tends to $\exp(-\pi^2 x^2/32)$. In particular \eqref{eq:cost} holds.
\end{theorem}
\begin{proof}
This time arrange the angles in decreasing order, and set $\theta_i=a$ for $i\le0$, $\theta_i=0$ for $i>n$. Equation~\eqref{eq:fixed} is
\begin{equation}\label{eq:shift}
     \BG(\theta,m)=\prod_{i=1}^{n+m}\cos(\theta_{i-m}-\theta_i).
\end{equation}
For each residue $1\le r\le m$, let $k_r=q+\one_{\{r\le s\}}$. Its chain has $k_r$ interior vertices and $k_r+1$ gaps $\Delta\ge0$ summing to $a$. Concavity of $\log\cos$ bounds the product in that chain by $\cos(a/(k_r+1))^{k_r+1}$, with equality for equal gaps. These simultaneous equality conditions are feasible. Set
\[
   \theta_{r+jm}=a\,\frac{k_r-j}{k_r+1},\qquad 0\le j<k_r .
\]
At fixed $j$ the longer chains come first and have the larger angle. At the end of a row the shortest value $a(q-j)/(q+1)$ is at least the next row's largest $a(q-j)/(q+2)$. Equal-length rows are immediate. Thus the angles are globally ordered as required. Empty chains give a single factor $\cos a$, covering $m>n$ and $n=0$. Multiplication proves~\eqref{eq:best}.

For $m=O(\sqrt n)$, each $k_r+1=n/m+O(1)$. The expansion of $\log\cos z$ gives
\[
 -\log\max\BG=\frac{a^2}{2}\sum_r\frac1{k_r+1}
 +O\!\left(\sum_r(k_r+1)^{-3}\right)=\frac{a^2m^2}{2n}+o(1).
\]
In the pure joint comparison the threshold is $B^2\ge1-\eps^2$. The optimum cannot decrease when extra catalyst vacuum modes are available. Applying the limit to $n$ just below and just above the coefficient in~\eqref{eq:cost} proves the inversion.
\end{proof}

For example, five catalyst modes and two Bell targets give a three-interior and a two-interior chain. Figure~\ref{fig:chains} separates the two chains. The sorted angles are $a(3/4,2/3,1/2,1/3,1/4)$ and the exact overlap is $\cos(a/4)^4\cos(a/3)^3$. These catalysts are not vacua of a homogeneous critical chain: when $n/m$ grows, a positive fraction of their angles stays in a fixed subinterval of $(0,a)$ and contributes positive entropy per pair.

\begin{figure}[htbp]
\centering
\includegraphics[width=.91\linewidth]{figures/chains.pdf}
\caption{The optimal step-$2$ matching for five catalyst pairs. Each row spans the entanglement-angle interval $[0,a]$ with $a=\pi/4$. Filled circles are catalyst angles; open squares are the product and Bell endpoints. Four equal gaps in the odd chain and three in the even chain maximize the joint overlap. Horizontal position denotes angle, not physical distance.}\label{fig:chains}
\end{figure}

\section{Covariance gaps and passive marginals}\label{sec:density}
A passive Gaussian state on $n$ modes is specified by its occupation covariance $K$, $0\le K\le I$. In its diagonal basis it is a product of Bernoulli density matrices with mean occupations $\nu_j$. For $d$-mode passive covariances $F,G$ write, as in \cite[Eq.~(5)]{Kera},
\[
 \kappa(F,G\mid K)=\inf_U D\big(U\rho_{K\oplus F}U^\dagger,\rho_{K\oplus G}\big),
\]
where $U$ ranges over passive Fock unitaries. Here $d$ counts modes, not Schmidt rank. The angle $b(v)=\arcsin\sqrt v$ moves a Bernoulli probability to the positive unit quarter-circle. Its arc metric resolves the square-root singularities near empty and filled modes.

\begin{proposition}[Passive fidelity alignment]\label{prop:mixed}
For passive mixed Gaussian states with increasing occupation-angle lists $x,y$ in $[0,\pi/2]$, the maximum root fidelity under passive conjugation is $\prod_j\cos(x_j-y_j)$. For general even Gaussian mixed states, the folded-angle version on $[0,a]$ gives an upper bound under even Gaussian conjugation, without asserting saturation.
\end{proposition}
\begin{proof}
For passive pure purifications one may place one particle in each system--purifier pair, in the orbital $\sin(x_j)c_j^\dagger+\cos(x_j)d_j^\dagger$. These are Slater determinants. The principal angles with one of the parties give the full unfurled occupation angles, and their physical overlap is the determinant of the occupied frames, this time without a Nambu square root. Lemma~\ref{lem:angles} bounds any passive purification overlap by the displayed product.

For full-rank states this bound applies to the mixed root fidelity as well. To see the restriction on the Uhlmann rotation, write $\rho=c\,\Gamma(H)$, $H=K(I-K)^{-1}>0$, with $\Gamma$ the exterior-power representation. The product of the two positive square roots is, up to a positive constant, $\Gamma(H_1^{1/2}H_2^{1/2})$. Its polar unitary is the exterior-power representation of the one-particle polar unitary. Thus in the canonical purification the maximizing purifier rotation can be passive (complex conjugation and a fixed particle-hole convention on the purifier do not change this class). Aligned products attain the bound by their Bernoulli fidelity. Singular covariances follow by approximation.

For the active bound, purify by vectorizing $\sqrt\rho$ against maximally entangled Gaussian pairs, with the conjugate mode order on the auxiliary side. In a canonical basis this purification has precisely the folded angles of the mixed spectrum at the one-mode level. A change of physical Gaussian basis changes the purification frame locally on both copies. For full rank, $\sqrt{\rho_1}\sqrt{\rho_2}=M$ is an invertible even Gaussian operator. Its polar unitary is Gaussian: conjugation by $M$ and by $M^\dagger$ preserves the complex linear span of the Majoranas. For $H=M^\dagger M>0$ the conjugation map $X\mapsto HXH^{-1}$ is positive self-adjoint on Hilbert--Schmidt space, as is seen in its eigenbasis. Its inverse square root on that space is $X\mapsto H^{-1/2}XH^{1/2}$ and preserves the same invariant span. Hence the even unitary $MH^{-1/2}$ acts orthogonally on the Majoranas. Its conjugate purifier action is again Gaussian. Theorem~\ref{thm:orbit} therefore bounds the Uhlmann maximum, and approximation removes full rank. It is an upper bound even when orientations are relaxed. Nothing in this proof allows one to rotate the exterior of a prescribed laboratory state.
\end{proof}

\begin{theorem}[Angular-gap estimate]\label{thm:gaps}
Sort the eigenvalues of $K$ increasingly and adjoin $\nu_0=0$, $\nu_{n+1}=1$. Set
\[
 S(K)=\sum_{j=0}^n[b(\nu_{j+1})-b(\nu_j)]^2,\qquad
 \delta=\max_{0\le j\le n}(\nu_{j+1}-\nu_j).
\]
Then $\kappa(F,G\mid K)\le\min(1,d\sqrt{S(K)})$. When $\delta\le1/4$,
\begin{equation}\label{eq:dense}
 S(K)\le\frac{\pi^2}{2}\delta+
              \frac{\delta}{2}\log\frac{1-\delta}{\delta}.
\end{equation}
In particular an $\eta$-dense passive spectrum gives
$\kappa=O(d\sqrt{\eta\log(1/\eta)})$ as $\eta\downarrow0$.
\end{theorem}
\begin{proof}
For $d=0$ the distance is zero. Otherwise sort the angles of $K\oplus F$ and $K\oplus G$ as $x$ and $y$. In a common diagonal basis the two products have root fidelity $B=\prod_k\cos(x_k-y_k)$. The fidelity--distance bound and $1-\prod_k(1-u_k)\le\sum_k u_k$ for $0\le u_k\le1$ give
\[
       D^2\le 1-B^2\le\sum_k\sin^2(x_k-y_k)\le\|x-y\|_2^2.
\]
Extend $b_j=b(\nu_j)$ constantly outside $[0,n+1]$. Both $x_k,y_k$ lie between $b_{k-d}$ and $b_k$, by counting how many entries can be displaced by the insertion. The sequence $b_k-b_{k-d}$ is a sum of $d$ translates of the nonnegative angular gaps. The triangle inequality in $\ell^2$ now gives the first estimate. This constructive upper bound does not require optimizing trace distance via fidelity.

For \eqref{eq:dense}, group the gaps from zero up to the first eigenvalue at least $\delta$; the group ends at or before $2\delta$. Its squared angular gaps sum to at most $b(2\delta)^2\le\pi^2\delta/4$. Here $\arcsin z/z$ is increasing on $(0,1)$ and its value at $1/\sqrt2$ is $\pi/(2\sqrt2)$. Reflection gives the same bound at the other endpoint. Interior gaps lie in $[\delta,1-\delta]$ and satisfy $(\int_I b')^2\le\delta\int_I b'^2$. Since $b'(v)^2=1/[4v(1-v)]$, their total gives the second term. In \cite{Kera}, $\eta$-dense means every point of $[0,1]$ lies within $\eta$ of some eigenvalue. Thus $\delta\le2\eta$. This proves the improvement over their sufficient bound $11d\eta^{1/4}$ for the same mixed marginal distance.
\end{proof}

For the uniform occupancy mesh $j/(n+1)$, $S(K)\sim (\log n)/(2n)$. Indeed write $h=1/(n+1)$. The first and last increments have squares $O(h)$. On each remaining interval up to $1/2$, monotonicity traps the squared increment between $h^2 b'(jh)^2$ and $h^2 b'((j+1)h)^2$. The total difference of these two sums is $O(h)$. The harmonic sum contributes $(h/4)\log(1/h)+O(h)$ per endpoint, proving the equivalent. For an insertion $0\mapsto1$ the aligned \emph{purified} distance satisfies $D^2=1-\prod_j\cos^2(b_{j+1}-b_j)\sim S(K)$ on this mesh. Thus the logarithm has content for the angular construction. We have not proved necessity of that rate for mixed trace distance.

In the pure catalyst problem, use instead folded occupations in $[0,1/2]$, adjoin both endpoints, and define $S_{\rm fold}$ by the same sum. The fixed-catalyst optimum gives $D\le m\sqrt{S_{\rm fold}}$. Treating only the lower endpoint as singular gives
\[
 S_{\rm fold}\le\frac{\pi^2}{4}\delta+
                       \frac{\delta}{4}\log\frac{1-\delta}{\delta}
 \quad(\delta\le1/4).
\]
For one Bell pair the product has a cosine factor for \emph{each} gap, so vanishing maximal angular gap is necessary for $D\to0$. It is sufficient for each fixed $m$ since $S_{\rm fold}\le a\,\max_j(b_{j+1}-b_j)$.

\section{Regular entanglement-energy ladders}\label{sec:ladder}
Fold the one-particle entanglement energies onto the positive axis. A level of energy $E$ contributes
\[
 \nu(E)=(1+\ee^E)^{-1},\quad
 \theta(E)=\arctan(\ee^{-E/2}),\quad
 \theta'(E)=-\frac1{4\cosh(E/2)} .
\]
An ordered shift through $m$ levels moves the angle by about $(m/\rho)|\theta'(E)|$ when the density per unit energy is $\rho$. The boundary at the last level must be checked, even if the low-energy spacings are perfectly regular.

\begin{theorem}[Regular-ladder limit]\label{thm:ladder}
Let $\rho\to\infty$, $m=O(\sqrt\rho)$ and $E_j=(j-\alpha)/\rho$ for $1\le j\le n$, where $0\le\alpha<1$ is fixed. Suppose $n/\rho-\tfrac12\log\rho\to+\infty$. Then
\begin{equation}\label{eq:ladder}
       -\log\BG=\frac{m^2}{16\rho}+o(1),\qquad
 V:=\sum_j E_j^2\nu(E_j)(1-\nu(E_j))
       \sim\frac{\pi^2}{6}\rho .
\end{equation}
For a perturbed ladder let $0\le E_1\le\cdots\le E_n$, $e_j=(j-\alpha)/\rho$ and $n/\rho\to\infty$. For each fixed $K$ assume $\max_{e_j\le K}|E_j-e_j|=o(\rho^{-1/2})$. Set $\theta_j=\theta(E_j)$ for $1\le j\le n$, pad by $a$ on the left and zero on the right, and write $\Delta_i=\theta_{i-m}-\theta_i$. For the fidelity limit assume the first tail condition below; for the variance limit assume the second:
\[
 \lim_{K\to\infty}\limsup_{\rho\to\infty}
     \sum_{\substack{1\le i\le n+m\\i>n\ {\rm or}\ e_i>K}}\Delta_i^2=0,
 \qquad
 \lim_{K\to\infty}\limsup_{\rho\to\infty}
     \frac1\rho\sum_{E_j>K}E_j^2\nu(E_j)(1-\nu(E_j))=0 .
\]
\end{theorem}
\begin{proof}
Use~\eqref{eq:shift}, with padded endpoint angles $a$ and zero. The first $m$ differences from $a$ contribute $O(m^3/\rho^2)=o(1)$ in squared sum on the exact ladder. For unpadded indices in a bounded energy interval, the mean-value theorem and a Riemann sum give
\[
 \sum_{\substack{m<i\le n\\E_i\le K}}
       (\theta_{i-m}-\theta_i)^2
        =\frac{m^2}{\rho}\int_0^K\theta'(E)^2\,dE+o(1).
\]
A uniform $o(\rho^{-1/2})$ perturbation changes each difference on a fixed window by $o(\rho^{-1/2})$. Cauchy--Schwarz shows it changes the square sum there by $o(1)$; the first $m$ terms are also negligible. Cutting the perturbed sum at $e_i\le K$ avoids a moving index boundary. On the exact ladder, interior tail differences are bounded by $C(m/\rho)\exp[-E_i/2]$, hence contribute $O((m^2/\rho)\ee^{-K})$. The last $m$ padded terms contribute $O(m\exp[-(n-m)/\rho])=o(1)$ by the cutoff hypothesis. For perturbed ladders the explicit tail assumption takes their place. These estimates give $\max_i|\Delta_i|\to0$ and bounded $\sum_i\Delta_i^2$. The expansion $-\log\cos\Delta=\Delta^2/2+O(\Delta^4)$ and $\int_0^\infty\theta'^2=1/8$ prove the first result.

The variance is the variance of the negative log probability for the independent Bernoulli Schmidt factors. Its Riemann-sum integral is $\int_0^\infty E^2\ee^{-E}(1+\ee^{-E})^{-2}dE=\pi^2/6$. For example, integrate the exponential expansion termwise, justified by $\sum_{k\ge1}2/k^2<\infty$. The exact tail is bounded by the integral of a constant times $(1+E^2)\ee^{-E}$. On compact windows the perturbed empirical measures $\rho^{-1}\sum_j\delta_{E_j}$ converge to Lebesgue measure by the assumed grid approximation and ordering. The second tail condition then gives the same integral. Boundedness of its integrand alone does not control spectral mass escaping to high energies.
\end{proof}

Figure~\ref{fig:ladder} compares the finite product with its leading term. For fixed $\eps$, let $u_\eps=-\log(1-\eps^2)$. On the exact ladder (or with the hypotheses uniform for $m/\sqrt{\rho}$ on bounded ranges), the maximum Gaussian yield is
\[
       m_{\rm G}(\eps)=\frac{\sqrt{48}}{\pi}\sqrt{Vu_\eps}
                            +o(\sqrt V).
\]
Indeed the successive sorted differences only increase under enlarging $m$ with decreasing padded $\theta$ (the factors for the extended tail are at most one). Testing two fixed ratios on opposite sides of the threshold suffices. For $m=O(\sqrt V)$, the root fidelity is $\exp[-\pi^2m^2/(96V)]+o(1)$. These statements concern a \emph{pure finite} catalyst, not a vacuum window. Even in a critical system the application requires information beyond a density-of-states slogan.

\begin{figure}[htbp]
\centering
\includegraphics[width=.93\linewidth]{figures/regular-ladder.pdf}
\caption{Relative difference $100[(-\log B_{\rm G})/(m^2/(16\rho))-1]$ on the exact ladder with $\alpha=1/2$ and $n=\lceil\rho(\log\rho+5)\rceil$. Each marker uses the full finite angle product, including both padded endpoints. Lines join the computed values for fixed $m/\sqrt\rho$, not fits or error bounds. These spectra meet the cutoff hypothesis of Theorem~\ref{thm:ladder}; they are not interval spectra measured in a critical vacuum.}\label{fig:ladder}
\end{figure}

\section{What an unrestricted spectral limit gives}\label{sec:rank}
For a pure bipartite state with decreasing Schmidt probabilities $p_i$, the Schmidt rearrangement of Leung and Wang \cite{LW} gives the optimal local-unitary joint overlap with $d$-dimensional maximally entangled output:
\begin{equation}\label{eq:spec}
      B_{\rm spec}(p,d)=\sum_{i=1}^{\operatorname{rank}p}
                       \sqrt{p_i p_{\lceil i/d\rceil}/d}.
\end{equation}
Indeed the two amplitude matrices have singular values $\sqrt{p_i}$ and $\sqrt{p_{\lceil i/d\rceil}/d}$. The trace rearrangement inequality gives the bound and alignment of their Schmidt bases attains it. For instance at $p=(.31,.22,.17,.13,.09,.05,.03)$ and $d=2$, it gives $B=0.85701061$ and $D=0.51529876$.

There is also a one-sided version, valid with a mixed controlled window. If Alice only acts unitarily on $A_0$, clean output and workspace, trace everything else out. For a return of the original joint state and a Bell factor, the actual marginal is a unitary conjugate of $\rho_{A_0}$ tensored with a pure ancilla, and the ideal marginal has eigenvalues of $\rho_{A_0}\otimes I_d/d$ with the workspace still pure. Root fidelity increases on tracing. The maximum over marginal conjugations is~\eqref{eq:spec}, now with $p=\operatorname{spec}\rho_{A_0}$: a variational formula for trace norm and the singular-value rearrangement inequality bound the fidelity by sorted square-root products, with equality for aligned eigenbases. Thus \eqref{eq:spec} is an \emph{upper bound} on global fidelity under this support restriction, even if Bob is unrestricted. An inaccessible purification is not handed to Bob.

Under the same normal log-rank hypothesis, Zhang, Liu and Chen \cite[Supplement II.2, Theorem~1]{zhang} obtain the limiting optimal root fidelity for LOCC. Since local unitaries are a subclass, their theorem implies the following upper bound but not its attainment by unitaries. We give a direct proof for unitaries.

\begin{proposition}[Logarithmic rank envelope]\label{prop:clt}
Sample rank $I$ with probabilities $p_i$. Suppose $(\log I-c_N)/s_N$ converges weakly to a standard normal with $s_N\to\infty$. If $\log d_N/s_N\to x\ge0$, then $\limsup B_{\rm spec}(p,d_N)\le\exp(-x^2/8)$. The same conclusion follows from this CLT for information $-\log p_I$.
\end{proposition}
\begin{proof}
For the replicated target, sample $J=d(I-1)+K$, with $K$ independent uniform on $\{1,\ldots,d\}$. The correction $\log(dI)-\log J$ is tight: for $I\ge2$ it is at most $\log2$ and for $I=1$ its upper tail at $t$ is at most $\ee^{-t}$. Thus the normalized target log rank converges to a normal shifted by $x$. For a finite interval partition with two tail bins, Cauchy--Schwarz bounds~\eqref{eq:spec} by the affinity of the bin masses. Pass to the limit at continuity points, refine on compact sets and take the tails outward. The two limiting normal densities have affinity $\exp(-x^2/8)$ by completing the square. For the last assertion, if $C_p(k)=\sum_{i\le\lfloor k\rfloor}p_i$ and $L=-\log p_I$, then for $u>0$
\[
 \Pr(L\le t)\le C_p(\ee^t)\le\Pr(L\le t+u)+\ee^{-u}.
\]
At most $\lfloor\ee^t\rfloor$ entries can have mass at least $\ee^{-t}$; among the first $\lfloor\ee^t\rfloor$ entries those smaller than $\ee^{-t-u}$ have total at most $\ee^{-u}$. Take $u\to\infty$ with $u/s_N\to0$. See also \cite[Supplement II.3]{zhang}.
\end{proof}

At error $\eps$ the resulting upper envelope is $m\log 2\le2s_N\sqrt{u_\eps}+o(s_N)$ (an unbounded normalized shift separates all fixed central windows and has zero limiting affinity). When $s_N=\sqrt V$, the Gaussian ladder yield coefficient is $\sqrt{12}\log 2/\pi\simeq0.764304$ times the envelope. On the exact regular ladder the needed CLT follows for the independent centered Bernoulli information terms by Lindeberg's theorem: terms of size above $\eta\sqrt V$ can occur only at $E>\eta\sqrt V$, whose share of $V$ vanishes by the same tail integral. Neither this ratio nor the finite-error LOCC curve of \cite{zhang} asserts a matching unrestricted \emph{unitary} lower bound.

The infinite Powers product built from the binary pair below has a log-periodic spectral staircase, as van Luijk et al.\ show in \cite[Theorem~58, Remark~59 and Lemma~60]{Powers}. Their norm-distance result does not identify the limiting joint fidelity attained by unitaries on finite tensor powers at fixed target rank. For an explicit calculation, take $n$ independent pairs with Schmidt probabilities $(3/4,1/4)$. The variance is $3n(\log 3)^2/16$ and the information CLT is binomial. All folded angles are $\pi/6$, so \eqref{eq:fixed} gives $\cos(\pi/6)\cos(\pi/12)$ for $m=1$, independently of $n$. Even the unrestricted one-Bell overlap tends only to $\cos(\pi/12)$, not to one.

To verify the latter limit, write $K_k=\sum_{j=0}^k\binom nj$, $p^{(k)}=(3/4)^{n-k}(1/4)^k$ for the right endpoint and the per-rank probability on plateau $k$. Uniformly for $|k-n/4|\le n^{2/3}$, $K_{k-1}/K_k\to1/3$. In fact the ratios of consecutive multiplicities converge to $1/3$ backwards for any fixed number of steps, with a summable geometric bound farther backwards, so $K_k/\binom nk\to3/2$. On this window the ranks $\lceil i/2\rceil$ for $K_{k-1}<i\le K_k$ fall in plateau $k-1$ or $k$, since $2K_{k-2}<K_{k-1}<2K_{k-1}<K_k$. The fraction in $k-1$ tends to $1/2$ as it is $K_{k-1}/(K_k-K_{k-1})$. Divide the summand of~\eqref{eq:spec} by its source probability. Its two possible factors are $\sqrt{3/2}$ and $1/\sqrt2$, with limiting equal weights. The atypical source mass tends to zero and its contribution to affinity is at most the square root of that mass. The limiting mean is $(\sqrt3+1)/(2\sqrt2)=\cos(\pi/12)$. Integer plateau summation at $n=8192$ gives $D=0.2588190451$. The microscopic staircase survives weak convergence.

The same count works for each fixed integer target rank $d$. Write $\log d=\ell A+\delta$, where $A=\log 3$, $\ell$ is an integer and $0\le\delta<A$. On a typical plateau $k$, the boundary between target indices $k-\ell-1$ and $k-\ell$ is at $i=dK_{k-\ell-1}$. Dividing by $K_{k-1}$ puts this boundary at $\ee^\delta+o(1)$ and the source plateau at $(1,3+o(1)]$. These errors are uniform since $\ell$ is fixed. At a coincident endpoint the fraction assigned to a neighboring third plateau is $o(1)$ and its affinity factor remains bounded. Conditional on the plateau, rank is uniform. Thus fractions $(\ee^\delta-1)/2$ and $(3-\ee^\delta)/2$ in the limit have affinity factors $\sqrt3\,\ee^{-\delta/2}$ and $\ee^{-\delta/2}$, respectively. Their weighted sum gives
\[
 \lim_{n\to\infty}B_{\rm spec}(p,d)
 =\frac{\sqrt3\,\ee^{-\delta/2}+\ee^{\delta/2}}{\sqrt3+1}
 =\frac{\cosh[(A-2\delta)/4]}{\cosh(A/4)}.
\]
For $d=2$ this recovers the preceding count; for a whole-period shift the limit is one.

For a critical interval, consider the explicit additional moment assumption
\[
  \log\tr\rho_R^z=-b_R(z-z^{-1})+g_R(z),\quad b_R\to\infty,\qquad
  g_R(1-t/\sqrt{2b_R})=o(1)
\]
for bounded real $t$ near zero. The log moment generating function of $(L-2b_R)/\sqrt{2b_R}$ then tends to $t^2/2$, by Taylor expansion. Thus \eqref{eq:spec} implies $m\log 2\le2\sqrt{2b_Ru_\eps}+o(\sqrt{b_R})$ for actual \emph{supported} unitaries. Calabrese and Lefevre's scaling formula \cite{CL} suggests $b_R=(c/6)\log(R/a_0)+O(1)$ for two endpoints, with half that logarithmic coefficient for one endpoint (lattice spacing $a_0$). Regularity of the remainder is an input, not a lattice theorem here. In the associated continuous rank model $i=I_0(2\sqrt{b\log(\lambda_{\max}/\lambda)})$, $\lambda_{\max}=\ee^{-b}$, the density in $y=\log i$ is $q(y)=\exp(y-b-z^2/(4b))$ with $y=\log I_0(z)$. Its continuous mass is $1-\ee^{-b}$, the complement of the top atom. At $b=640$ the normalized continuous model has variance about $1279.50$ and affinity about $0.88245$ for a shift $\sqrt{2b}$, close to $\ee^{-1/8}$. This illustrates the envelope; it is not a local limit theorem for a spin chain.

\section{Mode count, support and elapsed time}\label{sec:time}
\subsection{A local circuit for the mode-optimal catalyst}
Give each party a line of main modes $e_1,\ldots,e_{m+n}$ and a parallel line of clean modes $w_0,\ldots,w_{m+n}$. Put the $m$ empty outputs first, then the catalyst in the order of~\eqref{eq:shift}. One cycle consists of the simultaneous swaps $e_i\leftrightarrow w_{i-1}$, followed by the simultaneous swaps $e_i\leftrightarrow w_i$, $1\le i\le m+n$ in both layers. The main line shifts left one cell and the last cell becomes empty. The interior work line returns to zero. Its boundary sink $w_0$ receives the ejected first mode, which is empty on each of the first $m$ cycles. Both parties make the same permutation using quadratic fermionic mode swaps with their occupation signs. After $m$ cycles the angle lists of actual and ideal read
\[
    (\theta_1,\ldots,\theta_n,0^m)
       \quad\hbox{and}\quad (a^m,\theta_1,\ldots,\theta_n).
\]
Their joint root fidelity is \eqref{eq:shift}. The optimum of Theorem~\ref{thm:best} is thus attained in $2m$ parallel swap layers in a fixed-width ladder geometry. With incident interaction strength bounded by a constant times $J$, this takes $O(m/J)$ time, independent of $n$. Preparation of the highly entangled catalyst is not charged.

There is a useful stricter variant, illustrated by Cleve's one-pair ladder \cite{Cleve}. Place $N$ catalyst pairs on a rail in descending angles $\theta_i=a(N+1-i)/N$, with empty output $e_0$. First swap every $e_i$ with its clean $w_i$, $1\le i\le N$, then swap $w_i$ with $e_{i-1}$. The output is \emph{exactly} the first Bell pair and is decoupled. The workspace returns exactly. The joint overlap is $\cos(a/N)^N$ and the trace error is $a/\sqrt N+O(N^{-3/2})$. Yet in any fixed initial neighborhood Alice's catalyst marginal tends to a maximally mixed state on its main modes (with clean spectators). Its \emph{supported} upper overlap \eqref{eq:spec} tends to $1/\sqrt2$. Distant simultaneous changes can return the catalyst much more accurately without signalling to the output. Thus no state-independent truncation to the output's backward cone can preserve global fidelity, even approximately in this example. These specially arranged states do not model the vacuum considered next.

\subsection{An output-information bound and two radii}
Consider a sequence of long one-dimensional chains in a pure vacuum, with fixed local dimension and a fixed lattice spacing absorbed in distances. Alice and Bob independently control their half chains. Their contiguous output registers, initially product, lie within $r_{\rm out}=O(m+1)$ of the cut. Clean product work cells have bounded density. No interaction crosses the cut. Terms have fixed finite range and sum of norms per site bounded by $J$, uniformly in time. Success means that the final pure state is within trace distance $\eps$ of the whole original vacuum, the returned workspace and $m$ Bell pairs, uniformly in sufficiently long chains. All entropy estimates below are required uniformly for the windows used, or in the fixed-window thermodynamic limit before a large-time limit.

\begin{proposition}[Output-only time bound]\label{prop:time}
Suppose the vacuum mutual information of adjacent $R$-site windows satisfies $I(A_R:B_R)=(c/3)\log R+O(1)$. Then for fixed $\eps<1$ the yield is $O(\log(2+JT))$, and
\[
 \limsup_{JT\to\infty}\frac{m}{\log(1+JT)}
              \le\frac{c}{3(1-\eps^2)\log 2}.
\]
\end{proposition}
\begin{proof}
For finite-depth range-bounded circuits the output marginal depends only on bounded backward cones on its two sides. Each cone defines a local channel on the true input marginal, regardless of correlations with the exterior. For Hamiltonians truncate separately to each window. The quasi-locality estimate for bounded time-dependent local generators \cite[Theorem 2]{BK}, applied to norm-one output observables, gives a bound $C(m+1)\exp[-\mu(R-r_{\rm out}-vT)]$, after adjusting constants for the range and choosing $v=O(J)$. One can obtain it by integrating the commutator with boundary terms in Duhamel's formula, applying a Lieb--Robinson bound and summing the exponentially decaying one-dimensional tail. By duality the truncated output marginal is within $\delta$ in trace distance when
\[
 R=O\big(m+JT+\log((m+1)/\delta)+1\big)
\]
with a sufficiently large buffer. Its construction uses only product channels on $\rho_{A_RB_R}$ and uncorrelated local registers.

Write $d=2^m$. Global pure-state success guarantees output Bell-projector acceptance at least $1-\eps^2$. The truncated state $\tau$ therefore has acceptance $f\ge1-\eps^2-\delta$. Its product of marginals has acceptance $g=d^{-1}\tr(\tau_A^T\tau_B)\le1/d$. Measure the Bell projector in the relative entropy for mutual information. The binary data-processing inequality yields, with $h_2$ the binary entropy in nats,
\[
 I(A_R:B_R)\ge I(\tau)\ge f\log(1/g)-h_2(f)
                      \ge (1-\eps^2-\delta)m\log 2-\log 2 .
\]
For fixed $\delta<1-\eps^2$, this first gives $m\le C'\log(2+JT+m)$. If $m>2+JT$ the inequality already bounds $m$ by an absolute constant; otherwise it gives $m=O(\log(2+JT))$. Now choose $\delta=1/\log(2+JT)$ in the large-time limit. The bound on $R$ gives $\log R\le\log(1+JT)+O(1)$, yielding the coefficient.
\end{proof}

In the infinite XX chain, the block entanglement entropy is $S(R)=\tfrac13\log R+O(1)$ by Jin and Korepin \cite{JK}, so $I(A_R:B_R)=2S(R)-S(2R)$ supplies the hypothesis with $c=1$. For another critical lattice it must be checked. An integrated spatial control cost, such as that studied by Schwartzman \cite{cost}, is not parallel time.

One can retain an inner window of radius $r$ as well as the outputs. A successful depth-$D_0$ protocol implies the existence of product local channels with
\[
 (\Lambda_A\otimes\Lambda_B)(\rho_{A_RB_R})
       \ \simeq_\eps\ \rho_{A_rB_r}\otimes\Phi_{2^m},
 \qquad R\ge r+r_{\rm out}+c_0D_0
\]
where $\simeq_\eps$ denotes trace distance at most $\eps$ and $c_0$ depends only on the circuit range. This follows by exactly tracing out everything outside the retained circuit cones. For Hamiltonians the same proof by quasi-locality works with error $\eps+\delta$ and buffer $R-r-r_{\rm out}\ge vT+\mu^{-1}\log[C(r+m+1)/\delta]$. This is only a relaxation: the separate channels can now discard the annulus and need not restore its purification. A uniform $O(\sqrt{\log R})$ yield bound at fixed $R/r>1$ for this \emph{mixed} conversion would improve Proposition~\ref{prop:time} by taking $r$ proportional to $1+JT$. The return problem is unresolved. Entropy continuity would incur the growing Hilbert-space dimension, and an unsmoothed negativity spectrum \cite{neg} is not a fixed trace-error estimate.

\section{Circuits supported in the half-filled XX vacuum}\label{sec:xx}
\subsection{A transition amplitude with its exterior intact}
For $x,y=-R,\ldots,R-1$, the infinite half-filled XX chain has correlation kernel
\[
 C_{\rm vac}(x,y)=
 \begin{cases}\frac12,&x=y,\\
 \sin(\pi(x-y)/2)/[\pi(x-y)],&x\ne y .
 \end{cases}
\]
It is the Fourier projection onto the occupied Fermi interval compressed to the controlled sites. Append $m$ output modes on each side in a product state with one particle per output pair (Alice occupied at even $j$, Bob at odd $j$, $0\le j<m$). Let $C$ extend $C_{\rm vac}$ by those diagonal occupations. Write $U=U_A\oplus U_B$ for a supported passive transformation and $V$ for a change of basis taking each occupied output orbital to $(a_j+b_j)/\sqrt2$. Here $V$ denotes the \emph{target}, not an across-cut gate.

\begin{proposition}[Supported vacuum overlap]\label{prop:det}
The thermodynamic joint root fidelity of these fixed passive gates is
\begin{equation}\label{eq:det}
                    B_\infty(U)=|\det(I-C+CV^\dagger U)|.
\end{equation}
For active even Gaussian gates with Majorana orthogonals $O=O_A\oplus O_B$ and target $V_M$, the corresponding expression is
\begin{equation}\label{eq:active}
                    B_\infty(O)=|\det(I-C_M+C_M V_M^TO)|^{1/2}.
\end{equation}
Here $C_M=K^\dagger\operatorname{diag}(C,I-C^T)K$ in a normalized Majorana-to-Nambu basis change $K$.
\end{proposition}
\begin{proof}
In a finite Slater vacuum let $P=QQ^\dagger$ project onto the occupied columns including output occupations, and extend the transition matrix $W=V^\dagger U$ by identity outside the window. The global overlap equals $|\det(Q^\dagger WQ)|$. For $J_0$ the isometry embedding the window, write $W=I+J_0(W_{\rm win}-I)J_0^\dagger$. Sylvester's identity reduces the determinant to $\det[I+(J_0^\dagger PJ_0)(W_{\rm win}-I)]$. This is also the fermionic trace identity \cite{Klich}. Replacing the finite-window compression by its pointwise thermodynamic limit gives \eqref{eq:det}. The same compression argument on the Nambu projector in~\eqref{eq:transition}, now with $W$ the relative Bogoliubov transformation, gives \eqref{eq:active}. Either conjugate covariance convention gives the same modulus when used consistently. For passive $W$, the hole factor is the conjugate of $\det[C+(I-C)W]$. Multiplying its unconjugated matrix on the right by $W^\dagger$ gives $I-C+CW^\dagger$, whose determinant is the conjugate of $\det(I-C+CW)$ by Sylvester's identity. Hence the two factors have equal modulus. Taking the square root recovers \eqref{eq:det}. A sign from choosing a Spin lift has no effect.
\end{proof}

The determinant is the expectation of a supported \emph{transition operator} in the original pure global state; it does not optimize over purifications of a reduced state. For fixed gates, $R$ and $m$, the finite-chain overlaps converge to the displayed values, so every tolerance strictly larger than the limiting trace error is met for all sufficiently long chains. This is not a convergence estimate uniform in $R$.

\subsection{Numbers with three different meanings}
An isolated open XX chain can be put in passive pair coordinates. For half length $8$, single-Bell Gaussian and unrestricted optimum overlaps are $0.857168$ and $0.860071$, respectively. At half length $20$ they are $0.869633$ and $0.876349$. Applying a particular isolated-chain pair permutation to the central interval of a larger open chain does not give the isolated fidelity. With half length $N=8R$, the comparisons (isolated, embedded) are $(0.857168,0.496333)$ at $R=8$, $(0.866859,0.458991)$ at $R=16$, and $(0.875084,0.473302)$ at $R=32$. The embedding leaves the exterior untouched, and the full Slater determinant measures its return. These examples invalidate this prescription as an automatic lower bound, not every possible supported construction.

The embedding test uses only isolated Alice occupations between $1/2+10^{-11}$ and $1-10^{-9}$ to form the chosen passive shift; other modes are left unchanged. For the subsequent supported-window searches the passive search uses real orthogonal matrices, a subset of passive controls. A fixed-seed local search seeks to maximize the log modulus of the determinant, using tangent antisymmetric gradients and backtracking along matrix exponentials. The active search starts from the passive matrices, perturbs them off the number-conserving subgroup and uses the same type of line search. A finite-difference derivative check precedes each search family.

The relevant objectives are \eqref{eq:det} and \eqref{eq:active}. Table~\ref{tab:xx} records attained root fidelities for passive matrices and for active matrices initialized at passive solutions, with no certificate of global maximality. A third quantity has the opposite meaning: if Alice is restricted to Gaussian unitaries on her $R$ sites and local output and clean work modes, trace to her marginal and apply Proposition~\ref{prop:mixed} with the folded angles of its covariance and the source/target output insertions. The resulting bound is the right side of~\eqref{eq:fixed} for those angles, \emph{even if Bob is unrestricted}. It is not in general attained in the presence of the vacuum reference. At $R=512,m=1$ this upper bound is $0.9388582$, without a construction at that radius. Figure~\ref{fig:window} displays which radii have an actual circuit.

\begin{table}[htbp]
\centering\small
\caption{Half-filled infinite XX vacuum. The passive and active $B_\infty$ columns give achieved fidelities, not estimated optima. Depth counts parallel nearest-neighbor rotation layers for the passive circuit only. Dashes mean no value reported.}\label{tab:xx}
\begin{tabular}{@{}rrrrrr@{}}
\toprule
$R$&$m$& Passive $B_\infty$&Active $B_\infty$&Gaussian upper $B$&Depth\\
\midrule
2&1&0.7194977&\multicolumn{1}{c}{---}&\multicolumn{1}{c}{---}&3\\
4&1&0.7656260&0.7656260&0.8819901&7\\
8&1&0.7912628&0.7913219&0.8964198&15\\
16&1&0.8113517&0.8113676&0.9071549&31\\
32&1&0.8279108&0.8279980&0.9158588&63\\
64&1&0.8419418&0.8419938&0.9230800&127\\
128&1&0.8539103&\multicolumn{1}{c}{---}&0.9291674&255\\
\addlinespace[2pt]
16&2&0.6536408&\multicolumn{1}{c}{---}&0.8229300&33\\
32&2&0.6806278&0.6807598&0.8387974&65\\
64&2&0.7040283&0.7041007&0.8520767&129\\
\addlinespace[2pt]
64&4&0.3722219&\multicolumn{1}{c}{---}&0.5594126&133\\
\bottomrule
\end{tabular}
\end{table}

The small active improvements do not establish an advantage of pairing gates. Most searches stop at an iteration budget with nonzero gradient. Projecting the active matrices onto their exact special orthogonal groups changes the reported overlaps by less than $3\cdot10^{-14}$. These are floating-point checks, not enclosures.

\begin{figure}[htbp]
\centering
\includegraphics[width=.93\linewidth]{figures/window.pdf}
\caption{Finite support, $m=1$. Filled circles are achieved joint fidelities of compiled passive circuits with the exterior retained. Triangles bound joint fidelity by relaxing to Alice's Gaussian marginal. A vertical segment shows the unresolved gap at a common radius, not a statistical interval. At $R=2$ only a passive circuit is shown; at $R=256,512$ only upper bounds are shown. The data do not extrapolate to larger support or elapsed time.}\label{fig:window}
\end{figure}

\subsection{Realizing and checking the passive gates}
Each saved passive solution is a pair of real mode matrices. Correct rounding by polar projection before attempting a decomposition. For $\ell=R+m$ modes per party, eliminate each subdiagonal entry by an adjacent two-row Givens rotation, sweeping columns left to right and rows bottom to top. The remaining diagonal consists of signs implementable as onsite phases. Reverse the rotations after those phases. At most $\ell(\ell-1)/2$ rotations are required. In the elimination on column $k$ and lower row $i>k$ (one-based), assign time slot $2k-1+\ell-i$. Within a slot the row pairs are disjoint. Within a column or across successive columns every pair of rotations sharing a row keeps its elimination order. The largest slot is at most $2\ell-3$. Reversing the schedule gives the same depth bound, consistent with nearest-neighbor Gaussian compilation \cite{FLO}. A rotation by $t\in[-\pi,\pi]$ takes $|t|/J$ for a local hopping term of norm $J$; all gates of a layer can run together. The phases take at most $\pi/J$. The resulting duration is at most $\pi(2\ell-2)/J$ for $\ell\ge2$.

For literal qubit pairs the ordering signs must be included. Order the physical modes as Alice's catalyst, $a_0,\ldots,a_{m-1}$, $b_{m-1},\ldots,b_0$, then Bob's catalyst. Relative to an abstract ordering with the two catalyst blocks first and output modes grouped by party, moving the fixed-$m$-particle output block through Bob's catalyst gives the factor $(-1)^{m N_{B,\mathrm{cat}}}$ on the input and target; conjugate Bob's transformation by that onsite sign. Reversing the $b$ order makes the fermionic target alternation a product of Alice output signs, corrected by $Z_{a_j}$ whenever $m-1-j$ is odd (up to a common phase). Indeed in the ordered product of Bell orbitals a chosen $b_i$ passes every subsequent chosen $a_j$ and every subsequent chosen $b_j$ upon sorting into physical order, giving $m-1-i$ inversions. Replacing $b$ indicators by complementary $a$ indicators changes only a constant sign. The shared-particle Bell target is thus a product of ordinary $(\ket{10}+\ket{01})/\sqrt2$ pairs. Local spin $X$ operations can prepare the needed occupied outputs from all zeros and flip Bob's outputs at the end to give the standard even Bell encoding. Those optional pulses are not counted as passive Gaussian controls.

At $R=128,m=1$ the passive schedule uses 255 rotation layers, taking about $591.223/J$ including onsite phases. Its global trace error is $0.52042024$. The recorded serial reconstruction errors are below $5\cdot10^{-15}$ in operator norm relative to the projected matrices; the parallel reconstructions separately passed a $10^{-11}$ tolerance. Fifty-decimal-place evaluations of four compiled gate lists, including this largest one, reproduce the double-precision overlaps within $5\cdot10^{-14}$. Small-chain checks compare the passive window determinant with a full Slater overlap and literal qubit amplitudes for up to three output pairs. Active checks compare full Fock-space quadratic evolution, the full Nambu overlap and the window formula for one and two outputs. As further controls, random Gaussian orbit samples with up to eight pairs obey the analytic upper bound, and direct Fock-space passive and active mixed comparisons test the different conventions in Proposition~\ref{prop:mixed}. Uniform covariance meshes were checked up to 65,535 modes, and regular energy ladders up to density 16,384. Restricted pure-orbit checks also compare Fock evolution with~\eqref{eq:transition}. The large active matrices were not compiled as physical gate lists. None of the finite-radius data imply an asymptotic globally returning construction.

\section{Conclusions}
The sharp quadratic resource law counts paired modes in a pure Gaussian catalyst. Its proof supplies both a finite converse and the angles attaining it. It explains why a regular ladder has a calculable optimal Gaussian yield, while the Bernoulli staircase shows why a modular central limit alone fails to predict even unrestricted unitary success. A laboratory controlling a window of a critical vacuum has a different input: the window is mixed and its particular exterior must be restored. The finite determinants address that requirement for genuinely supported circuits. Locality for distributed controls only reduces the retained marginals to product-channel problems. A return-sensitive bound for those mixed problems, or a uniform large-radius lower construction, would be needed to determine a square-root logarithmic elapsed-time law.

\section*{AI disclosure}
This contribution contains a mix of human-written and AI-generated text.
Mark Gladden directed the research at EQP.ai, selected the problems, developed research and validation methods, and oversaw the work. Generative AI assisted with the mathematical development and analysis. Astra 6.2 assisted with literature comparison, numerical validation, writing and revision. Gemini Neon High reviewed the preceding draft, figures and selected numerical records; it did not rerun the computations. The results are presented with written proofs. No human proof verification or formalization is claimed.

\end{document}